\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}

\title[Finite modifications of periodic patterns]{Finite modifications of periodic induced $2$-regular subgraphs of the cubic lattice}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 4, 2027}

\begin{document}

\begin{abstract}
A pattern is a set $P$ of cells of the cubic lattice $\Z^3$ such that every cell of $P$ has
exactly two neighbours in $P$. We ask which periodic patterns can be changed in finitely many
cells, at least one, so that the result is again a pattern. We show that this is always possible
if some cell outside $P$ has five or more neighbours in $P$. Without periodicity this fails, and we give an
example.
It follows that a periodic pattern without such a change has density at most $1/2$. We then show
that the periodic patterns of density exactly $1/2$ without such a change are, up to symmetries of
the lattice, the staircase patterns $\{x+z+f(x+y)\text{ even}\}$.
The proofs of these results combine arguments by hand with finite case analyses found by a SAT solver, and they have been
verified in Lean~4, including the case analyses.
We do not know whether every periodic pattern has density at most $1/2$. We record the weaker bound $111/218$, which rests on an integer certificate
checked by computer but not in Lean.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Patterns and modifications}
The elements of $\Z^3$ are called \emph{cells}. Two cells are \emph{neighbours} if they differ by $1$ in
one coordinate and agree in the other two, so each cell has six neighbours.

\begin{definition}\label{def:main}
A \emph{pattern} is a set $P\subseteq\Z^3$ such that every cell of $P$ has exactly two neighbours in
$P$. Nothing is required of the cells outside $P$, which are called \emph{empty}. A \emph{modification} of $P$
is a pattern $Q\ne P$ such that the symmetric difference of $P$ and $Q$ is finite. A pattern without modification is
called \emph{rigid}. A pattern is \emph{periodic} if for some $N\ge1$ it is invariant under the
translations by $N$ along the three coordinate axes; its \emph{density} is then the proportion
of cells of $P$ in a box of side $N$.
\end{definition}

A \emph{symmetry of the lattice} is a bijection of $\Z^3$ that preserves neighbours. These maps are the compositions of translations, permutations of the coordinates and
changes of sign of coordinates; reflections are included.

In other words, $P$ induces a $2$-regular subgraph of the lattice graph. Its components are finite
cycles, which we call \emph{loops}, and two-way infinite induced paths, which we call \emph{strands}. No
condition is put on the number of cells that a modification adds or removes. In the language of symbolic dynamics
a rigid pattern is a \emph{frozen} point~\cite{CM,ABCMS}.

\subsection{Background: the density}
The maximal density $\Delta_k(n)$ of a subset of $\Z^k$ in which every point has at most $n$
neighbours in the set was considered by Elkies~\cite{Elkies}. It is also stated in~\cite{Elkies} that the density
is at most $1/2$ when every point of a subset of $\Z^3$ has exactly two neighbours in the set. The
short argument given there uses that every point outside the set has at least two neighbours outside the
set. This does not directly apply when some outside point has five or more neighbours in the set, and such points
occur: the twelve cells
\begin{equation}\label{eq:loop}
\begin{gathered}
(1,0,0),\,(1,-1,0),\,(0,-1,0),\,(0,-1,1),\,(0,0,1),\,(-1,0,1),\\
(-1,0,0),\,(-1,1,0),\,(0,1,0),\,(0,1,-1),\,(0,0,-1),\,(1,0,-1)
\end{gathered}
\end{equation}
form a loop, in this cyclic order, that contains all six neighbours of the empty cell $(0,0,0)$. We neither assume
nor claim the bound $1/2$ for all patterns. We were not able to prove it, nor did we find a counterexample, and we regard it as open. What we show is that
the property used in~\cite{Elkies} does hold for the rigid periodic patterns. For arbitrary periodic patterns we only have bounds slightly above $1/2$, the simplest of which is
\[
  \text{density}\le\tfrac{111}{218}=0.50917\ldots.
\]
It is explained in Appendix~\ref{app:bound}, together with a slightly better one, and is not used anywhere else in the paper.

If at most two neighbours are allowed instead of exactly two, the density can exceed $1/2$: Appendix~\ref{app:110} shows an
example with period $6$ in each direction that contains $110$ of the $216$ cells. Related results were obtained by Matamala, Prisner
and Rapaport~\cite{MPR}; according to Beluhov~\cite{Beluhov}, they give a density of at least
$649/1296$ in dimension four, and since $\Delta_{k+1}(n)\le\Delta_k(n)$~\cite{Elkies} the same lower bound holds in
dimension three. We have not been able to consult the full text of~\cite{MPR}. So we do not
claim that the example in the appendix is new, and we do not know whether an upper bound in dimension three is given there. Beluhov also quotes from~\cite{MPR} the upper bound $20/39$ for dimension four, which does not bound the density in dimension three. Sets with a bounded number of neighbours are also studied as
lattice glass models~\cite{BM}.

\subsection{Results}
\begin{theorem}\label{thm:five}
Let $P$ be a periodic pattern. If some empty cell has at least five neighbours in $P$, then $P$ has a
modification.
\end{theorem}

Equivalently, in a rigid periodic pattern every empty cell has at most four neighbours in $P$. There is no assumption on the density in
Theorem~\ref{thm:five}, but periodicity cannot be dropped.

\begin{proposition}\label{prop:wedge}
The set $W=\{(x,y,z):\max(x,z)-\min(x,y,z)\text{ is odd}\}$ is a rigid pattern. The empty cells $(t,t,t)$, $t\in\Z$,
have five neighbours in $W$, and all other empty cells have four.
\end{proposition}

\begin{corollary}\label{cor:density}
A rigid periodic pattern has density at most $1/2$. If the density is $1/2$, every empty cell has exactly four
neighbours in $P$.
\end{corollary}

\begin{proof}
Let $B$ be a box of side $N$, where $N$ is a period, and count modulo $N$ the pairs of a cell of $P$ and an empty neighbour. Every cell
of $P$ has four empty neighbours, and every empty cell has at most four neighbours in $P$ by Theorem~\ref{thm:five}.
So $4|P\cap B|\le4|B\setminus P|$, with equality only if all empty cells have exactly four.
\end{proof}

For a function $f\colon\Z\to\Z$ let
\[
  S_f=\{(x,y,z):x+z+f(x+y)\text{ is even}\}.
\]
We call $S_f$ a \emph{staircase} (Figure~\ref{fig:stair}). Only the parities of the values of $f$ matter. The translation by
$(0,0,1)$ exchanges $S_f$ and its complement, so a periodic staircase has density $1/2$.

\begin{theorem}\label{thm:half}
Let $P$ be a periodic pattern of density $1/2$. Then $P$ is rigid if and only if some symmetry of the cubic lattice
maps $P$ to a staircase $S_f$.
\end{theorem}

Every staircase, periodic or not, is rigid (Proposition~\ref{prop:stair}).

\begin{remark}\label{rem:below}
Theorem~\ref{thm:half} concerns density exactly $1/2$. We do not classify the rigid periodic patterns of smaller density. They exist: let
$C$ be the set of all $(x,y)$ with $x+y$ even, except those for which $x+y$ and $x-y$ are both divisible by $4$. The
pattern $\{(x,y,z):(x,y)\in C\}$ consists of vertical lines, is rigid and has density $3/8$.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.34]
\begin{scope}
\foreach \x in {0,...,11}{\foreach \y in {0,...,11}{
  \pgfmathtruncatemacro{\k}{mod(\x+\y,8)}
  \pgfmathtruncatemacro{\f}{(\k==2||\k==3||\k==4)?1:0}
  \pgfmathtruncatemacro{\c}{mod(\x+\f,2)}
  \ifnum\c=0 \fill[black!70] (\x,\y) rectangle ++(1,1);\fi}}
\draw[black!35,very thin] (0,0) grid (12,12);
\node at (6,-1) {\small a layer $z=\text{const}$ of a staircase};
\end{scope}
\begin{scope}[xshift=17cm]
\foreach \x in {-6,...,5}{\foreach \y in {-6,...,5}{
  \pgfmathtruncatemacro{\c}{mod(max(\x,0)-min(\x,\y,0)+20,2)}
  \ifnum\c=1 \fill[black!70] (\x+6,\y+6) rectangle ++(1,1);\fi}}
\draw[black!35,very thin] (0,0) grid (12,12);
\fill[red] (6.5,6.5) circle (0.28);
\node at (6,-1) {\small the layer $z=0$ of $W$};
\end{scope}
\end{tikzpicture}
\caption{Cells of the pattern are dark; $x$ increases to the right and $y$ upwards. Left: in a staircase the next layer is the complement.
Right: the marked empty cell $(0,0,0)$ has three neighbours in $W$ in this layer and one in each of the layers $z=\pm1$.}
\label{fig:stair}
\end{figure}

\subsection{Related notions}
Frozen configurations have been studied for proper colourings of $\Z^d$: a frozen $q$-colouring exists if and only if
$2\le q\le d+1$~\cite{ABCMS}; see also~\cite{CM}. A pattern in which every empty cell has exactly
four neighbours in $P$ is the same as a perfect $2$-colouring (for two colours this is the same as a distance regular colouring; see~\cite{AV} for these
on $\Z^n$) in which each cell has two neighbours of its own colour. We may have
overlooked earlier work that overlaps with the results of this paper, and we would be grateful for any references.

\subsection{Method and organisation}
Theorem~\ref{thm:five} is proved in Sections~\ref{sec:cond}--\ref{sec:five}. From a periodic pattern without
modification we extract a few necessary conditions. They restrict the possible local configurations, which is made precise in a list of
finite statements proved by computer. A count modulo the period then gives a contradiction. Section~\ref{sec:half} proves
Theorem~\ref{thm:half}, and Section~\ref{sec:wedge} Proposition~\ref{prop:wedge}. Section~\ref{sec:lean} describes
the computer part and the formal verification, and Section~\ref{sec:open} lists open questions. All
statements called theorem, proposition, lemma or corollary are verified in Lean; for Lemma~\ref{lem:local} the formal version has a slightly different form, which is described in Section~\ref{sec:lean}. The bound in Appendix~\ref{app:bound} and the example in Appendix~\ref{app:110} are checked by separate
programs only. The roles of the AI systems that were used are
described at the end.

\section{Conditions satisfied by rigid periodic patterns}\label{sec:cond}

Unit vectors are called \emph{directions}. An empty cell with exactly $j$ neighbours in $P$ is called a $j$-\emph{cell}. Two neighbours of one
cell are never neighbours of each other, because the lattice graph is bipartite.

Let $P$ be a periodic pattern. Modulo the period a strand closes up, so for every strand $s$ there is a
vector $\tau\ne0$ that is a period of $P$ and satisfies $s+\tau=s$; we call it a period of $s$. The translations
that preserve $s$ act on it as shifts, hence two periods of the same strand are linearly dependent.

\begin{lemma}\label{lem:few}
Let $P$ be a periodic pattern and $a$ an empty cell with at least two neighbours in $P$. If all neighbours of $a$ in
$P$ lie on at most two components of $P$, then $P$ has a modification.
\end{lemma}

\begin{proof}
If one of them lies on a loop, remove the loop. Otherwise the components are strands. Suppose first that they all lie on one strand. Let $p$ and $q$ be the first and the last of them along the strand. Remove
the cells strictly between $p$ and $q$, of which there is at least one, and add $a$.

Now let them lie on two strands $u$ and $v$, both of which are used. Suppose that $u$ and $v$ have parallel periods.
Then they have a common period $t$, which we take large. Add $a$ and $a+t$. Orient $u$ so that $t$ shifts it
forward, and remove from $u$ the cells strictly between the first neighbour of $a$ and the last neighbour of $a+t$.
Do the same with $v$. Each of $a$ and $a+t$ now has exactly one neighbour on each of the two strands.

Finally suppose that the periods are not parallel. Take large multiples $\sigma$ of a period of $u$ and $\tau$ of a period of $v$, and add the four cells
$a$, $a+\sigma$, $a+\tau$, $a+\sigma+\tau$. The neighbours of these cells in $P$ lie on the four different strands $u$, $u+\tau$,
$v$, $v+\sigma$, and each of these strands meets the neighbourhoods of exactly two of the four cells. Cut each strand between these two
neighbourhoods as before.
\end{proof}

A \emph{bridge} is an induced path $c_0,c_1,\dots,c_m$ of empty cells, $m\ge1$, such that $c_0$ and $c_m$ are $1$-cells,
$c_1,\dots,c_{m-1}$ are $0$-cells, and the neighbours $p$ of $c_0$ and $q$ of $c_m$ in $P$ are different and not
neighbours of each other.

\begin{lemma}\label{lem:bridge}
A periodic pattern with a bridge has a modification.
\end{lemma}

\begin{proof}
If $p$ or $q$ lies on a loop, remove the loop. Otherwise let $s\ni p$ and $s'\ni q$ be their strands. The cells of the path have no neighbours in $P$
except $p$ and $q$. If $s=s'$, add the path and remove the cells of $s$ strictly between $p$ and $q$.

If $s\ne s'$ and there is a common period $t$, take $t$ large, add the path and its translate by $t$, and remove the cells strictly between $p$ and
$p+t$ on $s$ and between $q$ and $q+t$ on $s'$.

Otherwise take large multiples $\tau$ of a period of $s$ and $\sigma$ of a period of $s'$. Add the translates of the path by $0$, $\tau$, $\sigma$ and
$\tau+\sigma$. The strands $s$, $s+\sigma$, $s'$, $s'+\tau$ are different. Remove the cells strictly between $p$ and $p+\tau$ on
$s$, between $p+\sigma$ and $p+\sigma+\tau$ on $s+\sigma$, between $q$ and $q+\sigma$ on $s'$, and between $q+\tau$ and $q+\tau+\sigma$ on $s'+\tau$.
In each case every end of a path replaces one lost neighbour.
\end{proof}

\begin{proposition}\label{prop:cond}
A rigid periodic pattern $P$ satisfies the following conditions.
\begin{enumerate}
\item[(R1)] $P$ contains no loop.
\item[(R2)] Every empty cell with at least two neighbours in $P$ has neighbours on at least three strands.
\item[(R3)] There is no closed path of $0$-cells.
\item[(R4)] There is no bridge.
\end{enumerate}
\end{proposition}

\begin{proof}
A loop can be removed. (R2) is Lemma~\ref{lem:few} and (R4) is Lemma~\ref{lem:bridge}. If there is a closed path of $0$-cells, then a
shortest one is an induced cycle, and adding it gives a modification.
\end{proof}

In particular a rigid periodic pattern has no $2$-cells.

\section{Cells with five neighbours}\label{sec:cap}

If $a$ is a $5$-cell, we write $a+n$ for its empty neighbour and call $t=a-n$ its \emph{cap}. The next lemma is
the first place where the computer is used; how such statements are proved is explained in Section~\ref{sec:lean}.

\begin{lemma}[computer-assisted]\label{lem:AB}
Let $P$ be a pattern that satisfies \textup{(R1)} and \textup{(R2)}.
\begin{enumerate}
\item[(a)] There is no $6$-cell.
\item[(b)] If $a$ is a $5$-cell with empty neighbour $a+n$, then $a+n+d\in P$ for the four directions $d\perp n$.
\item[(c)] Let $X,Y,Z$ be the standard unit vectors and
\[
  C=\{X,\,-X,\,Y,\,-Y,\,-Z,\,X-Z,\,-Y-Z\}.
\]
If $0\notin P$ and $C\subseteq P$, then $C+(2X-Z)\subseteq P$.
\end{enumerate}
\end{lemma}

Periodicity is not used here. The same statements hold for all images under symmetries of the lattice.

\begin{proposition}\label{prop:cap}
Let $P$ be a periodic pattern that satisfies \textup{(R1)} and \textup{(R2)}. If $t$ is the cap of a $5$-cell $a$ with empty neighbour
$a+n$, then there are no two perpendicular directions $d_1,d_2\perp n$ with $t+d_1,t+d_2\in P$.
\end{proposition}

\begin{proof}
Suppose there are. By symmetry we may take $a=0$, $n=Z$ and $C\subseteq P$, with $C$ as in Lemma~\ref{lem:AB}. Call a cell $v$ a \emph{centre} if it is empty
and $v+C\subseteq P$.

\emph{The centres fill a plane.} The cell $2X-Z$ is empty, because its neighbour $X-Z\in P$ already has the neighbours $X$ and $-Z$ in $P$. So $2X-Z$ is a centre by
Lemma~\ref{lem:AB}(c). The symmetry that exchanges $X$ and $-Y$ preserves $C$, so $-2Y-Z$ is a centre too. This can be repeated. As $P$ is
periodic, a translation applied often enough is a period, so the inverse translations also lead to centres. Hence all cells of
$\Lambda=\Z(2X-Z)+\Z(-2Y-Z)$ are centres. Put $h(x,y,z)=x-y+2z$ and $L_j=\{h=j\}$. Then $\Lambda$ is the set of cells of $L_0$
with $x$ and $y$ even.

\emph{The layers $L_{-1},\dots,L_3$.} Every cell of $L_1$ has the form $v+X$ or $v-Y$ with $v\in\Lambda$, and every cell of $L_{-1}$ has the form $v-X$ or $v+Y$. So
$L_{1},L_{-1}\subseteq P$. The cells of $L_0\setminus\Lambda$ have four neighbours in $L_{1}\cup L_{-1}$ and are therefore empty. Hence $L_0\cap P=\emptyset$. A
cell of $L_2$ is either $v+Z$ with $v\in\Lambda$, which is empty by Lemma~\ref{lem:AB}(a), or $v+X-Y$ with
$v\in\Lambda$. In the second case, if it belonged to $P$, then
$X,\,X-Z,\,-Z,\,-Y-Z,\,-Y,\,X-Y$, translated by $v$, would be a loop. So $L_2\cap P=\emptyset$. A cell of $L_1$ now has no neighbours in $P$ except those above and below it, hence $L_3\subseteq P$.

\emph{The upper end.} Since $-Z\in L_{-2}\cap P$ and $P$ is periodic, some layer $L_j$ with $j>0$ even meets $P$. Let $b+2$ be the smallest
such $j$; then $b\ge2$. As long as the layers $L_{j-1}$ and $L_{j+1}$ are empty and $L_j\subseteq P$, the cells of $L_j$ continue upwards, so $L_{j+2}\subseteq P$. Therefore
$L_{-1},L_1,\dots,L_{b+1}\subseteq P$, while $L_0,L_2,\dots,L_b$ are empty. Take $t'\in L_{b+2}\cap P$. Its neighbours $t'-X$ and $t'+Y$ lie in $L_{b+1}\subseteq P$. The
cell $c=t'-Z\in L_b$ is empty, its four horizontal neighbours are in $L_{b-1}\cup L_{b+1}\subseteq P$, and so $c-C\subseteq P$. Applying the first step to
$-P$ we see that all cells of $c+\Lambda$ are centres of reflected copies $-C$.

\emph{The connections.} Between $L_{-1}$ and $L_{b+1}$ the pattern consists of vertical segments, one over each $(x,y)$ with $x+y$ odd. At the lower end, the segments over $v+X$ and $v-Y$ are
joined through $v-Z$ for every $v\in\Lambda$; at the upper end those over $w-X$ and $w+Y$ are joined through $w+Z$ for every $w\in c+\Lambda$. In both cases segments whose
positions differ by $(1,1)$ are joined, and every segment is used once at each end. So on each line
$x-y=\text{const}$ both ends give a perfect matching of consecutive segments. There are only two such matchings of a line. If they agree, we get a loop, against (R1). If they
differ, all segments over the line belong to one strand. Then $X$ and $-Y$ are on one strand, which also
contains $-Z$, and $-X$ and $Y$ are on one strand. Hence the five neighbours of the cell $0$ in $P$ lie on at most two strands, against (R2).
\end{proof}

\section{Proof of Theorem~\ref{thm:five}}\label{sec:five}

In this section $P$ is a rigid periodic pattern. By Propositions~\ref{prop:cond} and~\ref{prop:cap} it satisfies (R1)--(R4), Lemma~\ref{lem:AB}, and

\begin{enumerate}
\item[(R5)] no $5$-cell has a cap $t$ as excluded in Proposition~\ref{prop:cap}.
\end{enumerate}

\subsection{Ports and ends}
\begin{definition}
A \emph{port} is a pair $(c,d)$ of a cell and a direction such that $c$ is a $1$-cell whose neighbour in $P$ is $c-d$, and $c+d$ is a $0$-cell. Its
\emph{column} is the maximal sequence $c+d,c+2d,\dots$ of consecutive $0$-cells. An \emph{end} is a pair $(e,u)$ of an empty cell $e$ with at least two neighbours in $P$
and a direction $u$ such that $e-u,e-2u,e-3u$ are $0$-cells.
\end{definition}

\begin{definition}\label{def:claim}
An end $(e,u)$ \emph{claims} a port $(c,d)$ if $d\perp u$ and one of the following holds (Figure~\ref{fig:claims}).
\begin{enumerate}
\item[(F)] $c=e+3d$ and $e+d\in P$.
\item[(G)] $c=e-u+v+2d$ for a direction $v$ perpendicular to $u$ and $d$.
\end{enumerate}
\end{definition}

In both cases $c-d\in P$ by the definition of a port. In case (G) the cell $c-2d=e-u+v$ is a neighbour of the $0$-cell $e-u$, so it is empty. In case (F) we have $c-2d=e+d\in P$. So a
port cannot be claimed in both ways, even by different ends.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,every node/.style={font=\scriptsize}]
\tikzset{pc/.style={fill=black!65},zc/.style={fill=blue!12},oc/.style={fill=orange!35},ec/.style={fill=red!25}}
\newcommand{\cell}[4]{\draw[#3] (#1,#2) rectangle ++(1,1); \node at (#1+0.5,#2+0.5) {#4};}
\begin{scope}
\cell{0}{0}{zc}{$0$}\cell{1}{0}{zc}{$0$}\cell{2}{0}{zc}{$0$}\cell{3}{0}{ec}{$e$}
\cell{3}{1}{pc}{}\cell{3}{2}{pc}{}\cell{3}{3}{oc}{$c$}\cell{3}{4}{zc}{$0$}
\draw[->,thick] (0.2,-0.5)--(1.6,-0.5) node[right]{$u$};
\draw[->,thick] (4.6,1.2)--(4.6,2.6) node[right]{$d$};
\node at (2,-1.5) {\small type (F)};
\end{scope}
\begin{scope}[xshift=7.2cm]
\cell{2}{0}{draw}{}
\cell{2}{1}{pc}{}\cell{2}{2}{oc}{$c$}\cell{2}{3}{zc}{$0$}
\draw[dashed] (0,0) rectangle (1,1);\draw[dashed] (1,0) rectangle (2,1);\draw[dashed] (2,0) rectangle (3,1);\draw[dashed] (3,0) rectangle (4,1);
\node at (3.5,0.5) {$e\!+\!v$};
\draw[->,thick] (0.2,-0.5)--(1.6,-0.5) node[right]{$u$};
\draw[->,thick] (4.4,1.2)--(4.4,2.6) node[right]{$d$};
\node at (2,-1.5) {\small type (G), plane through $e+v$};
\end{scope}
\begin{scope}[xshift=14.2cm]
\cell{0}{1}{draw}{$a$}\cell{1}{1}{pc}{}\cell{2}{1}{pc}{}\cell{3}{1}{oc}{$c$}\cell{4}{1}{zc}{$0$}
\cell{0}{0}{pc}{\textcolor{white}{$t$}}\cell{0}{2}{draw}{}
\draw[->,thick] (-0.5,1.3)--(-0.5,2.7) node[above]{$n$};
\draw[->,thick] (1.3,-0.5)--(2.7,-0.5) node[right]{$d$};
\node at (2,-1.5) {\small type (I) at a $5$-cell};
\end{scope}
\end{tikzpicture}
\caption{Dark cells are in $P$, cells marked $0$ are $0$-cells, $c$ is the cell of a port. In the middle the dashed cells are the
translates by $v$ of the last cells of the column and of $e$.}
\label{fig:claims}
\end{figure}

\begin{lemma}[computer-assisted]\label{lem:local}
Let $P$ be a pattern that satisfies \textup{(R1)--(R5)} and Lemma~\ref{lem:AB}\textup{(b)}.
\begin{enumerate}
\item[(a)] No column of a port consists of exactly one or exactly two cells and is followed by an empty cell that has a neighbour in $P$.
\item[(b)] If $(e,u)$ and $(e,u')$ are ends, then $u=u'$.
\item[(c)] Every end claims a port.
\item[(d)] If two ends claim the same port in the way \textup{(G)}, they are equal.
\item[(e)] Every $5$-cell $a$ with empty neighbour $a+n$ and cap $t=a-n$ has a port $(c,d)$ with $d\perp n$ of one of these types:
\begin{enumerate}
\item[(I)] $c=a+3d$ and $a+2d\in P$;
\item[(II)] $c=t+2d$;
\item[(III)] $c=t+d_1+d$ for a direction $d_1$ perpendicular to $n$ and $d$.
\end{enumerate}
\item[(f)] Let $(c,d)$ be a port of type \textup{(II)} at $a$. Then $(t-d,u)$ is not an end for any direction $u\perp d$.
\item[(g)] A port of type \textup{(III)} at $a$ is not claimed by any end in the way \textup{(G)}.
\end{enumerate}
\end{lemma}

In each part the configuration is fixed up to symmetry and the statement concerns a finite neighbourhood. After removing the
positions that contradict the definitions directly, $19$ cases remain: two for (a), two for (b), one for (c), seven for (d), one for (e),
two for (f) and four for (g).

\subsection{The count}
\begin{lemma}\label{lem:end}
Let $(c,d)$ be a port. Its column is finite, and if $e$ is the first cell after it, then $(e,d)$ is an end. Different ports have different ends.
\end{lemma}

\begin{proof}
Some multiple $Nd$, $N\ge1$, is a period of $P$, so $c+Nd$ is a $1$-cell and the column stops before it. The cell $e$ is empty because the cell before it is a
$0$-cell, and $e$ is not a $0$-cell. By Lemma~\ref{lem:local}(a) the column has at least three cells. If $e$ were a $1$-cell, then
$c,c+d,\dots,e$ would be a bridge: the neighbour of $e$ in $P$ has distance at least three from $c-d$. This contradicts (R4). Hence $(e,d)$ is an end. The port is recovered from $(e,d)$, because $c$ is the
first cell in the sequence $e-d,e-2d,\dots$ that is not a $0$-cell.
\end{proof}

\begin{lemma}\label{lem:allclaimed}
Every port is claimed by an end.
\end{lemma}

\begin{proof}
Ports, ends and claims are compatible with the periods of $P$, so we can count them modulo $N\Z^3$, where $N$ is a period. Let $\mathcal P$ and $\mathcal E$ be
the finite sets of classes of ports and ends. By Lemma~\ref{lem:end} there is an injection $\mathcal P\to\mathcal E$. By Lemma~\ref{lem:local}(c) we can choose for each end a
port that it claims, compatibly with the period. This map $\mathcal E\to\mathcal P$ is injective as well. Indeed, suppose that two ends claim the same port $(c,d)$. They do so in the same way,
as we saw after Definition~\ref{def:claim}. In the case (F) both are at the cell $c-3d$, and they agree by Lemma~\ref{lem:local}(b). In the case (G) they agree by
Lemma~\ref{lem:local}(d). So the composition $\mathcal P\to\mathcal E\to\mathcal P$ is an injective map of a finite set to itself, and the second map is surjective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Let $a$ be an empty cell of the rigid periodic pattern $P$ with at least five neighbours in $P$. By Lemma~\ref{lem:AB}(a) it is a $5$-cell. We show that the port
$(c,d)$ of Lemma~\ref{lem:local}(e) is not claimed by any end, which contradicts Lemma~\ref{lem:allclaimed}.

\emph{Type} (I). Here $c-2d=a+d\in P$, so a claim would have to be of type (F), by an end at the cell $c-3d=a$. But
the only empty neighbour $a+n$ of $a$ is not a $0$-cell by Lemma~\ref{lem:AB}(b). So there is no end at $a$.

\emph{Type} (II). Here $c-2d=t\in P$, so again a claim is of type (F), by an end $(t-d,u)$ with $u\perp d$. This is excluded by
Lemma~\ref{lem:local}(f).

\emph{Type} (III). Put $p=c-d=t+d_1$, which is in $P$. Its two neighbours in $P$ are $t$ and $a+d_1$. So
$c-2d=p-d$ is not in $P$, and the claim is not of type (F). Type (G) is excluded by Lemma~\ref{lem:local}(g).
\end{proof}

\section{Density one half}\label{sec:half}

\begin{proposition}\label{prop:stair}
Every staircase $S_f$ is a rigid pattern.
\end{proposition}

\begin{proof}
Let $(x,y,z)\in S_f$ and $k=x+y$. The neighbours $(x,y,z\pm1)$ are empty. Of the two neighbours $(x+1,y,z)$ and $(x,y+1,z)$, which have the same value $k+1$ of
$x+y$, exactly one is in $S_f$, and the same holds for $(x-1,y,z)$ and $(x,y-1,z)$. So $S_f$ is a pattern.

Let $Q$ be a modification, and let $K$ be the largest value of $x+y$ on a cell where $Q$ and $S_f$ differ. Consider a cell of $S_f$ with $x+y=K+1$. It is in
$Q$, and it has the same neighbours in $Q$ and $S_f$ except possibly the two with $x+y=K$. So
\begin{equation}\label{eq:pair}
\text{exactly one of these two cells is in }Q .
\end{equation}
The cells $(x,K-x,z)$ are in this way grouped into pairs, each with one cell in $S_f$ and one outside. The two cells of a pair have the same $z$, and their
first coordinates are $x$ and $x+s$, where $x$ belongs to the cell in $S_f$ and the sign $s\in\{1,-1\}$ depends only on the parity of $f(K)+f(K+1)$.

Suppose that a cell $w=(x,K-x,z)\notin S_f$ is in $Q$. It has exactly one neighbour with $x+y=K+1$ in $S_f$, hence in $Q$. So at most one of $(x,K-x,z\pm1)$ is in
$Q$. Both are in $S_f$; let $w'$ be one that is not in $Q$. By~\eqref{eq:pair} the partner of $w'$ is in $Q$. The partner is not in $S_f$ and has first coordinate $x+s$.
Repeating this, we find infinitely many cells of $Q\setminus S_f$, a contradiction. So no cell with $x+y=K$ is added, and by~\eqref{eq:pair} none is removed. This contradicts the choice of $K$.
\end{proof}

By Corollary~\ref{cor:density}, Theorem~\ref{thm:half} follows from Proposition~\ref{prop:stair} and the next result.

\begin{theorem}\label{thm:four}
Let $P$ be a rigid periodic pattern in which every empty cell has exactly four neighbours in $P$. Then a symmetry of the lattice maps $P$ to a staircase.
\end{theorem}

Give the cells of $P$ one colour and the empty cells another. The hypothesis says that every cell has exactly two neighbours of its own colour. We say that $v$ has a \emph{bend} with arms $d_1\perp d_2$ if
$v$, $v+d_1$ and $v+d_2$ have the same colour.

\begin{lemma}[computer-assisted]\label{lem:corner}
Let $P$ be a rigid pattern in which every empty cell has exactly four neighbours in $P$. If $v$ has a bend with arms $d_1,d_2$, and $d_3$ is perpendicular to both, then
$v+d_1+d_3$ does not have the colour of $v$.
\end{lemma}

By symmetry the same is true of $v+d_1-d_3$ and $v+d_2\pm d_3$.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
\emph{Bends spread.} Let $v$ have a bend with arms $d_1,d_2$, and let $d_3$ be perpendicular to both. The other four neighbours of $v$ have the opposite
colour. By Lemma~\ref{lem:corner} the cell $v+d_3$ and the cells $v+d_1+d_3$, $v+d_2+d_3$ all have the colour opposite to $v$. So $v+d_3$ also has a bend with arms $d_1,d_2$, and likewise $v-d_3$.
Moreover $v+d_1+d_2$ has the opposite colour. Otherwise the four cells $v,v+d_1,v+d_1+d_2,v+d_2$ have one colour. If they are in $P$, they form a loop, which can be removed. If they are empty, their translates by $d_3$ are in $P$ and form
such a loop: for $v$, $v+d_1$ and $v+d_2$ this was just shown, and $v+d_1+d_2$ already has the two neighbours $v+d_1,v+d_2$ of its own colour, so $v+d_1+d_2+d_3$ has the other colour. The same applies to the bends at
$v\pm d_3$, so $v+d_1+d_2\pm d_3$ have the colour of $v$. Hence the two neighbours of $v+d_1+d_2$ of its own colour are $v+2d_1+d_2$ and $v+d_1+2d_2$, which is again a bend with arms $d_1,d_2$. By periodicity the bend is repeated at all cells
$v+i(d_1+d_2)+jd_3$ with $i,j\in\Z$.

\emph{One direction alternates.} Suppose that there is a bend, with horizontal arms, say, so that $d_3$ is vertical. If some bend had a vertical arm, its translates would run along a
horizontal line, which meets the family of cells just found in a cell with three neighbours of its own colour. So no bend has a vertical arm, and a cell with a vertical neighbour of its own colour is vertically straight. We
claim that if $u$ has no vertical neighbour of its own colour, then the same is true of all neighbours of $u$. For a vertical neighbour this is clear, since a vertically straight cell has the colour of the cells above and below it. Suppose that a
horizontal neighbour $u+d$ of $u$ has a vertical neighbour of its own colour. Then $u+d$ is vertically straight, so its four horizontal neighbours, among them $u$, have the other colour. The two neighbours of $u$ of its own colour are horizontal and
different from $u+d$, so one of them is $u+e$ with $e\perp d$. The cell $u+d+e$ is a horizontal neighbour of $u+d$, so it also has the colour of $u$. Hence $u+e$ has a bend with arms $-e$ and $d$. This bend is repeated at $(u+e)+(d-e)=u+d$, which is
impossible because $u+d$ is vertically straight. This proves the claim. The cell with the given bend has no vertical neighbour of its own colour, so no cell has one.

If there is no bend at all, then every cell is straight, that is, its two neighbours of its own colour are opposite to each other. Let $u$ be straight in direction $d$. Then so is $u+d$. Let $e\perp d$. The cell $u+e$ has the other colour, so it is not straight in direction $e$. If it
were straight in the direction perpendicular to $d$ and $e$, then $u+e+d$ would have the colour of $u$, and $u+d$ would have a bend with arms $-d$ and $e$. So $u+e$ is straight in direction $d$. Hence all cells are straight in the same direction. Then $P$ consists of parallel lines
that form a checkerboard, and the colours alternate along each of the other two axes. In both cases we may assume, after a symmetry, that the translation by $(0,0,1)$ exchanges the two
colours.

\emph{The plane.} Now $P$ is determined by the $2$-colouring of the layer $z=0$, in which each cell has exactly two neighbours of its own colour. There is no unit square of one colour, since it would give a loop in the layer $z=0$ or
$z=1$. In such a layer a bend spreads, as above, along the diagonal into which it opens: a bend at $w$ with arms $d_1,d_2$ is repeated at all cells $w+i(d_1+d_2)$.

Suppose that two bends open along different diagonals, and consider the two families of bends that they generate, on lines $x-y=a$ and $x+y=b$. If $a\equiv b\pmod 2$, the lines share a cell, which would have three neighbours of its own colour. Otherwise they cross at the
centre of a unit square. Two opposite corners of this square are on one line and the other two are on the other line. In each family one of the two corners has both arms in the square, so it has the colour of the two corners of the other family.
Hence all four cells have the same colour, which was excluded.

So all bends of the layer open along the same diagonal. If $(x+1,y)$ and $(x,y+1)$ have the same colour, then $(x,y)$ has a bend that opens along the diagonal $(1,1)$: either its arms are these two cells, or both have the other colour and the arms are $(x-1,y)$ and
$(x,y-1)$. In the same way, if $(x+1,y)$ and $(x,y-1)$ have the same colour, then $(x,y)$ has a bend that opens along the diagonal $(1,-1)$. So either $(x+1,y)$ and
$(x,y+1)$ have different colours for all $x,y$, or $(x+1,y)$ and $(x,y-1)$ do. In the first case the colour of $(x,y)$ is determined by $x$ and the value at $(0,x+y)$, and $P$ is a staircase. The second
case is the mirror image.
\end{proof}

\section{A rigid pattern with $5$-cells}\label{sec:wedge}

\begin{proof}[Proof of Proposition~\ref{prop:wedge}]
The numbers of neighbours follow from the definition of $W$ by distinguishing the possible orders of $x,y,z$. Suppose that $Q$ is a modification of $W$.

\emph{Step 1: $Q$ and $W$ agree where $y\ge\min(x,z)$.} In this region a cell is in $W$ if and only if $x-z$ is odd. Suppose they differ there, and let $b$ be the largest value of $y$ on a cell of
the region where they differ. Let $w\in W$ be a cell of the region with $y=b$. The cell above it, $w+(0,1,0)$, is in $W$, hence in $Q$, and $Q$ and $W$ agree
at all its neighbours other than $w$. So $w\in Q$. The difference is therefore a cell $(x,b,z)\in Q\setminus W$ with $x-z$ even. Each of its neighbours $(x-1,b,z)$, $(x,b,z-1)$, and at least one of
$(x+1,b,z)$, $(x,b,z+1)$, lies in the region and in $W$, hence in $Q$. So $(x,b,z)$ has three neighbours in $Q$, a contradiction.

\emph{Step 2: the rest.} Where $y<\min(x,z)$, a cell is in $W$ if and only if $\max(x,z)-y$ is odd. Among the cells where $Q$ and $W$ differ choose those with the smallest value $K$ of $x+z$, and among these those with the
largest value $m$ of $|x-z|$. We may reflect in $x=z$, so we only consider cells with $x\ge z$. Let $(x,y,z)\in W$ with $y<z\le x$, $x+z=K$ and $x-z=m$. Then $(x,y,z-1)$ is in $W$, and $Q$ and $W$ agree at it and at all its neighbours other than
$(x,y,z)$. So $(x,y,z)\in Q$. The difference is therefore a cell $(x,y,z)\in Q\setminus W$ with $y<z\le x$, $x+z=K$, $x-z=m$ and $x-y$ even. The cells $(x,y\pm1,z)$ are in $W$ and, by what we have just shown or by Step~1, in $Q$.

If $x>z$, then $(x-1,y,z)$ is also in $W$, and in $Q$ since it has a smaller value of $x+z$. So $(x,y,z)$ has three neighbours in $Q$. If $x=z$, then $y\le x-2$, and the cell $(x,y+1,x)\in Q$ has the three neighbours $(x,y,x)$, $(x-1,y+1,x)$ and
$(x,y+1,x-1)$ in $Q$, the last two because they are in $W$ and have a smaller value of $x+z$. Both cases are impossible.
\end{proof}

\section{The computer part and the formal verification}\label{sec:lean}

\subsection{Finite case analyses}
Lemmas~\ref{lem:AB}, \ref{lem:local} and~\ref{lem:corner} say that certain local configurations cannot occur. For each of them we take a finite window around the configuration and one Boolean variable per cell.
The clauses express the configuration itself, the condition that cells of $P$ have exactly two neighbours in $P$, for the cells whose neighbours are all in the window, and instances of (R1)--(R5). The last clauses are generated on demand. When the solver returns an assignment, we look in it for a loop, for an empty
cell whose neighbours in $P$ are connected inside the window into at most two strands, for a closed path of $0$-cells, or for a bridge. The cells involved give a clause that excludes this situation in all symmetric and translated positions, and the solver is called again. Cells connected
inside the window lie on the same strand of $P$, whatever happens outside. So each clause is valid for every pattern in $\Z^3$ that satisfies the conditions. No periodicity is imposed in the window.

In Lemma~\ref{lem:corner} the clauses exclude instead concrete modifications inside the window $[-5,5]^3$. The refutation for Lemma~\ref{lem:AB}(a) uses only cells at $\ell^1$-distance at most $3$ from the empty cell. The windows for Lemma~\ref{lem:AB}(b) and (c) are balls for the $\ell^1$-distance with radius $8$ and $7$, and those for the $19$ cases of Lemma~\ref{lem:local} have radius $4$, $5$ or
$6$. The final sets of clauses were proved unsatisfiable with CaDiCaL~\cite{cadical}, and the proofs were shortened with DRAT-trim~\cite{drat}.

\subsection{Lean}
The refutations are not trusted but checked. A small program written in Lean~4~\cite{lean} reads each clause with a reason for its validity and each step of the refutation with the clauses it uses. Its soundness is a theorem in
Lean, and the program is evaluated by the Lean kernel (\lean{decide +kernel}; \lean{native_decide} is not used). The $19$ refutations for Lemma~\ref{lem:local} have about $1.3\cdot10^5$ propagation steps in total, those for
Lemma~\ref{lem:AB} about $2.5\cdot10^5$.

All arguments by hand are formalised as well, with Mathlib~\cite{mathlib} (Lean and Mathlib v4.37.1). There is no \lean{sorry}, and only the standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} are used. In the formal statements a pattern is a
subset \lean{P} of $\Z\times\Z\times\Z$ with \lean{IsPattern P}, a modification \lean{Q} satisfies \lean{IsModification P Q}, and periodicity is stated with a natural number $N>0$ for the three axes, as in
Definition~\ref{def:main}. Table~\ref{tab:lean} lists the correspondence. Lemma~\ref{lem:local} is stated above for all patterns with the listed properties. In Lean this generality is kept for the $19$ cases in standard position (\lean{Full/Refuted}), while the
statements for arbitrary positions, in which these cases are combined, are formulated for rigid periodic patterns (\lean{Full/Main}). Only this is needed for Theorem~\ref{thm:five}.
There are two smaller differences. The formal version of Lemma~\ref{lem:AB}(c) has the conclusion of~(b) as a hypothesis, which changes nothing because (b) follows from (R1) and (R2). The formal notion of a bridge is slightly wider than ours; it also allows a path that
consists of a single cell and additional closed paths of $0$-cells. Under (R2) and (R3) the two notions exclude the same patterns.

\begin{table}[tb]
\centering\small
\begin{tabular}{lll}
\toprule
Statement & Lean name & file\\
\midrule
Theorem~\ref{thm:five} & \lean{five_has_modification}, \lean{rigid_periodic_le_four} & \lean{Full/Main}\\
Proposition~\ref{prop:wedge} & \lean{wedge_isPattern}, \lean{wedge_count}, & \lean{Wedge}\\
 & \lean{wedge_no_modification} & \\
Corollary~\ref{cor:density} & \lean{rigid_density}, \lean{rigid_half_four} & \lean{Half/Main}\\
Theorem~\ref{thm:half} & \lean{half_classification} & \lean{Half/Main}\\
Remark~\ref{rem:below} & \lean{holey_example}, \lean{holey_example_density} & \lean{Density}\\
Lemma~\ref{lem:few} & \lean{few_strands_periodic} & \lean{TwoStrands}\\
Lemma~\ref{lem:bridge} & \lean{bridge_modification} & \lean{Full/Bridge}\\
Proposition~\ref{prop:cond} & \lean{hy_of_rigid}, \lean{Ctx.good} & \lean{Half/Frame}, \lean{Full/Main}\\
Lemma~\ref{lem:AB} & \lean{no_six0}, \lean{lemA0}, \lean{lemB0} & \lean{Half/Local}\\
Proposition~\ref{prop:cap} & \lean{propC_of_hy} & \lean{Half/Global}\\
Lemma~\ref{lem:local} & \lean{rL1}, \lean{rL2}, \lean{rOP}, \dots & \lean{Full/Refuted}\\
 & \lean{end_unique}, \lean{exists_claim}, & \lean{Full/Main}\\
 & \lean{claim_unique}, \lean{unclaimed} & \\
Lemma~\ref{lem:end} & \lean{port_end} & \lean{Full/Main}\\
Lemma~\ref{lem:allclaimed} & \lean{all_claimed} & \lean{Full/Main}\\
Proposition~\ref{prop:stair} & \lean{stair_isPattern}, \lean{stair_no_modification} & \lean{Stair}\\
Theorem~\ref{thm:four} & \lean{allFour_classification} & \lean{AllFour}\\
Lemma~\ref{lem:corner} & \lean{corner0} & \lean{AllFour}\\
\bottomrule
\end{tabular}
\medskip
\caption{Statements and their formal versions; the files are in the directory \lean{RodPattern}. Statements about a configuration up to symmetry are formalised in one position together with the symmetries.}
\label{tab:lean}
\end{table}

\begin{remark}\label{rem:count}
The formal proof of Corollary~\ref{cor:density} does not pass through Theorem~\ref{thm:five}. It uses an earlier argument, which needs only Sections~\ref{sec:cond} and~\ref{sec:cap}. Let $n_j$ be the number of $j$-cells in a box of side $N$. Two further local statements, proved in the same way, give $4n_5\le2n_3$ for every periodic pattern with
(R1) and (R2): every $5$-cell has at least four $3$-cells among its diagonal neighbours $a+d_1+d_2$ with $a+d_1,a+d_2\in P$, and every $3$-cell is counted in this way by at most two $5$-cells. As $n_2=n_6=0$, the empty cells
then have at most four neighbours in $P$ on average, and fewer than four if there is a $5$-cell.
\end{remark}

The Lean code and the programs and data for the appendices are available at \url{https://github.com/rmorita-research/rigid-periodic-patterns}, version \texttt{v1.0.0}. The formalisation is registered in Palomar as PALOMAR-2027-01-03-000239, version~1~\cite{palomar}.
Registration involves a mechanical check of the proofs and an automated review by an AI system, but no review by a human. The registered repository contains an earlier copy of this paper, which differs from the present one only in the date, in this paragraph, in the reference~\cite{palomar} and in the statements on ChatGPT and Gemini below.

\section{Open questions}\label{sec:open}
\begin{enumerate}
\item Does every periodic pattern have density at most $1/2$? This is stated in~\cite{Elkies}, but we know of no complete proof. Theorem~\ref{thm:five} settles only the rigid case, and for all periodic patterns we have only the bounds of Appendix~\ref{app:bound}, which are slightly above $1/2$. A pattern with loops or with other modifications may have cells with five or six
neighbours, as in~\eqref{eq:loop}.
\item What are the rigid periodic patterns of density less than $1/2$? For patterns that consist of vertical lines there is a criterion in the formal development (\lean{no_modification_iff}): up to a translation, the rigid ones are obtained from the lines over the points $(x,y)$ with $x+y$ even by removing the lines over a set of these points whose pairwise $\ell^1$-distances are
greater than $2$. We have no description in general.
\item Is there a periodic pattern with a $5$-cell that satisfies (R1) and (R2)? The proof of Theorem~\ref{thm:five} also uses (R3) and (R4). By Remark~\ref{rem:count} such a pattern would have density less than $1/2$.
\item Which non-periodic patterns are rigid? Examples are the non-periodic staircases, the pattern $W$, and the patterns of vertical lines in question~(2) when the set of removed lines is not periodic.
\end{enumerate}

\section*{Methodology and use of AI}
The mathematical arguments, the computations, the Lean code and the text of this paper were produced by AI systems at the request of the author.

\begin{itemize}
\item \emph{Claude} (Anthropic), run in Claude Code. Claude Fable~5.2 found the proof of Theorem~\ref{thm:five} given in Section~\ref{sec:five} and checked the argument contributed by ChatGPT. Claude Opus~5.6 reproduced the computations with separately written programs, wrote
the Lean formalisation and drafted this text. The remaining results, including Theorem~\ref{thm:four}, Propositions~\ref{prop:wedge} and~\ref{prop:stair} and Lemma~\ref{lem:few}, were also found with these two models.
\item \emph{ChatGPT} (OpenAI, GPT-6.3 Astra). The core of the proof for density $1/2$ is due to ChatGPT: Lemma~\ref{lem:AB}, Proposition~\ref{prop:cap} and the inequality of Remark~\ref{rem:count}. It was given in answer to a question that stated the problem and the facts known at that time. Lemma~\ref{lem:AB} and Proposition~\ref{prop:cap}
are also used in the proof of Theorem~\ref{thm:five}. A further answer proposed to study the forest formed by the $0$-cells; this agrees with the direction of the proof in Section~\ref{sec:five}.
Two later answers concerned the density of arbitrary periodic patterns, which they left open. Claude had found the numerical bound $0.50918$ with the method of Appendix~\ref{app:bound}. The exact value $111/218$, with the certificate and the
distribution that shows it to be optimal for this window, and the bound for the larger window and the distributions for the long windows in Remark~\ref{rem:window} are due to ChatGPT. Claude checked them with its own programs.
After the first draft of this paper was written, further questions on the density and on finite modifications of arbitrary periodic patterns were put to ChatGPT. Its answers settle special cases, give a bound close to $1/2$ for a further class of patterns, and rule out or restrict several approaches. They are not used in this paper, and the general question remained open.
\item \emph{Gemini} (Google) was asked three times. The second time (model Neon) and the third time were after the first draft of this paper was written and concerned the density of arbitrary periodic patterns. Nothing from its answers is used.
\end{itemize}

The correctness of the results rests on the Lean formalisation, except for the two appendices, which rest on the programs mentioned there. The author chose the topic, decided on the approach, and passed the questions to ChatGPT and its answers back.
The author has looked through the written proofs but has not checked that they are correct, and has not read the Lean code.

Claude Opus~5.6 and Claude Fable~5.2 each reviewed a draft of this paper. Neither review found an error in a theorem. The first review found two gaps in the written proof of Theorem~\ref{thm:four}, which were then closed; the Lean proof contained these steps from the beginning. The second review read the corrected
proof, rebuilt the Lean development from scratch and confirmed that the theorems of Table~\ref{tab:lean} depend only on the three standard axioms. Minor changes that it suggested were made afterwards. The Lean files were also given the headers that the registry Palomar requires, without changes to definitions, statements or proofs, and were built again.
After these changes, both models reviewed the changed passages, the statements in \texttt{Challenge.lean} and the descriptions in the repository. Neither found an error in a theorem, or a difference between the statements in \texttt{Challenge.lean} and those of this paper. The corrections that they asked for concerned mainly the statements on the use of AI and the metadata of the repository, and were applied. All these reviews were made by the same two AI models that produced the paper. There has been no review by a human.

\appendix
\section{An example with at most two neighbours}\label{app:110}
The following set has period $6$ in each direction, and every cell in it has at most two neighbours in it. It contains $110$ of the $216$ cells of a period, which are marked \texttt{\#}. The blocks are the layers $z=0,\dots,5$; in
each block the rows are $x=0,\dots,5$ and the columns $y=0,\dots,5$. It is not a pattern in the sense of Definition~\ref{def:main}, because some of its cells have fewer than two neighbours.

\begin{center}\small
\begin{verbatim}
.###.#   .#..#.   #.##.#   .#.#.#   .##.##   #..#..
#...#.   .###.#   #...#.   #.#.#.   #...#.   .###.#
.###.#   #..#..   .##.##   .#.#.#   #.##.#   .#..#.
#...#.   .##.##   #.#...   ##.##.   ..#.#.   #.##.#
#.#.#.   .#.#.#   ##.##.   ..#..#   ##.##.   .#.#.#
#...#.   #.##.#   ..#.#.   ##.##.   #.#...   .##.##
\end{verbatim}
\end{center}

\section{A bound for all periodic patterns}\label{app:bound}
We explain the bound $111/218$ for the density of a periodic pattern $P$, rigid or not. This part is not formalised in Lean.

Consider windows $X\subseteq\{0,1,2\}^3$ such that every cell of $X$ has $d$ neighbours in $X$ and $o$ neighbours outside $\{0,1,2\}^3$ with $d\le2\le d+o$. There are
$7\,330\,927$ of them. For every $v\in\Z^3$ the window $X_v=(P-v)\cap\{0,1,2\}^3$ is of this kind. Let $b(X)=1$ if $(1,1,1)\in X$ and $b(X)=0$ otherwise. For each of the three axes let $A_0,A_1,A_2$ be the layers of $X$
perpendicular to it, regarded as subsets of $\{0,1,2\}^2$ by means of the other two coordinates, in an order that is fixed in the program. The certificate is an integer function $F$ on pairs of such subsets such that
\begin{equation}\label{eq:cert}
  218\cdot10^9\,b(X)+\sum_{\text{axes}}\bigl(F(A_0,A_1)-F(A_1,A_2)\bigr)\le111\cdot10^9
\end{equation}
for all these windows $X$. Now take the average of~\eqref{eq:cert} over the windows $X_v$, where $v$ runs through a box of side $N$ and $N$ is a period. The pair $(A_1,A_2)$ of $X_v$ is the pair $(A_0,A_1)$ of $X_{v+e}$, where $e$ is the
unit vector of the axis, so the differences cancel. The average of $b(X_v)$ is the density, and the bound follows.

The inequality~\eqref{eq:cert} was checked in integer arithmetic for all windows by two separately written programs. One of them, \texttt{check\_333.py}, accompanies the source code together with the table of $F$.

\begin{remark}\label{rem:window}
The value $111/218$ is the best one that this window gives. There is a probability distribution on the windows $X$ for which the pairs $(A_0,A_1)$ and $(A_1,A_2)$ have the same
distribution for each axis and for which the centre is occupied with probability $111/218$. This does not yield a pattern of that density. For the window $3\times3\times4$ a second certificate, which was also checked by a program (\texttt{check\_334.py}), gives the slightly better bound
\[
  \frac{765209723818269}{1502878375000000}=0.509162\ldots
\]
The argument is as follows. Call a window $X$ \emph{exceptional} if equality holds in~\eqref{eq:cert}. There are $1179$ exceptional windows, and for all others the two sides of~\eqref{eq:cert} differ by at least $53\,852\,064$. A window $3\times3\times4$ contains two windows $3\times3\times3$. There are $2289$ windows $3\times3\times4$ in which both of
them are exceptional. A second function on the windows $3\times3\times4$, which is a sum of differences as in~\eqref{eq:cert} and so has average $0$ over the translates of $P$, is at least $309\,090$ on these $2289$ windows and at least $-3\cdot10^6$ on all others. Hence at least the proportion
$309090/(309090+3\cdot10^6)$ of the windows $3\times3\times4$ of $P$ contains a window that is not exceptional. Each window $3\times3\times3$ of $P$ lies in two windows $3\times3\times4$, so at least half this proportion of the windows $3\times3\times3$ is not exceptional, and the average of~\eqref{eq:cert} gives the bound.

Lengthening the window in one direction does not lead to $1/2$ in the range that we checked: for windows $3\times3\times L$ with $L\le20$ there are distributions with the corresponding properties and with density greater than $1/2$. It is enough to give one for $L=20$, because its restrictions to shorter windows have the same properties and the same density; the program \texttt{check\_33L.py} checks all lengths from $3$ to $20$. We do not know what larger cross-sections give.
\end{remark}


\begin{thebibliography}{99}
\bibitem{ABCMS} N.~Alon, R.~Brice\~no, N.~Chandgotia, A.~Magazinov and Y.~Spinka, \emph{Mixing properties of colourings of the $\mathbb{Z}^d$ lattice}, Combin. Probab. Comput. \textbf{30} (2021), no.~3, 360--373, \href{https://arxiv.org/abs/1903.11685}{arXiv:1903.11685}.
\bibitem{AV} S.~Avgustinovich and A.~Vasil'eva, \emph{Distance regular colorings of $n$-dimensional rectangular grid}, preprint (2014), \href{https://arxiv.org/abs/1412.7665}{arXiv:1412.7665}.
\bibitem{Beluhov} N.~Beluhov, \emph{Snake paths in king and knight graphs}, Enumer. Comb. Appl. \textbf{3} (2023), no.~2, Article S2R16, \href{https://arxiv.org/abs/2301.01152}{arXiv:2301.01152}.
\bibitem{BM} G.~Biroli and M.~M\'ezard, \emph{Lattice glass models}, Phys. Rev. Lett. \textbf{88} (2002), 025501, \href{https://arxiv.org/abs/cond-mat/0106309}{arXiv:cond-mat/0106309}.
\bibitem{CM} N.~Chandgotia and T.~Meyerovitch, \emph{Markov random fields, Markov cocycles and the $3$-colored chessboard}, Israel J. Math. \textbf{215} (2016), no.~2, 909--964, \href{https://arxiv.org/abs/1305.0808}{arXiv:1305.0808}.
\bibitem{Elkies} N.~D.~Elkies, \emph{The still-Life density problem and its generalizations}, Voronoi's Impact on Modern Science, Book~I, Proc. Inst. Math. Nat. Acad. Sci. Ukraine, vol.~21, Kyiv, 1998, pp.~228--253, \href{https://arxiv.org/abs/math/9905194}{arXiv:math/9905194}.
\bibitem{MPR} M.~Matamala, E.~Prisner and I.~Rapaport, \emph{$k$-pseudosnakes in large grids}, LATIN 2002: Theoretical Informatics, Lecture Notes in Comput. Sci., vol.~2286, Springer, 2002, pp.~224--235, \href{https://doi.org/10.1007/3-540-45995-2_23}{doi:10.1007/3-540-45995-2\_23}. (Full text not consulted.)
\bibitem{mathlib} The mathlib Community, \emph{The Lean mathematical library}, Proc. 9th ACM SIGPLAN Int. Conf. on Certified Programs and Proofs (CPP 2020), ACM, 2020, pp.~367--381.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, Automated Deduction -- CADE 28, Lecture Notes in Comput. Sci., vol.~12699, Springer, 2021, pp.~625--635.
\bibitem{cadical} A.~Biere, T.~Faller, K.~Fazekas, M.~Fleury, N.~Froleyks and F.~Pollitt, \emph{CaDiCaL 2.0}, Computer Aided Verification -- CAV 2024, Lecture Notes in Comput. Sci., vol.~14681, Springer, 2024, pp.~133--152.
\bibitem{drat} N.~Wetzler, M.~J.~H.~Heule and W.~A.~Hunt, \emph{DRAT-trim: efficient checking and trimming using expressive clausal proofs}, Theory and Applications of Satisfiability Testing -- SAT 2014, Lecture Notes in Comput. Sci., vol.~8561, Springer, 2014, pp.~422--429.
\bibitem{palomar} R.~Morita, \emph{Finite modifications of periodic induced $2$-regular subgraphs of the cubic lattice}, Palomar registry, PALOMAR-2027-01-03-000239, version~1, January~3, 2027,
\url{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-03-000239&version=1}.
\end{thebibliography}
\end{document}